\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{ec-lmr8.tfm}{}{%
  \input{t1lmr.fd}%
  \DeclareFontShape{T1}{lmr}{m}{n}%
    {<-11>ec-lmr10 <11-15>ec-lmr12 <15->ec-lmr17}{}}
\IfFileExists{ec-lmtt9.tfm}{}{}
\IfFileExists{lmsy8.pfb}{}{%
  \input{omslmsy.fd}%
  \DeclareFontShape{OMS}{lmsy}{m}{n}{<-> lmsy10}{}}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An (8/5)n upper bound for pancake sorting},
  pdfauthor={Kazuyuki Amano}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{doi:#1}}}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\HH}{\mathcal H}
\newcommand{\bl}[2]{[#1,#2]}
\newcommand{\seq}[1]{\ensuremath{(#1)}}
\newcommand{\cost}{\mathcal B}
\newcommand{\rowname}[1]{\ensuremath{\mathrm{#1}}}

\title{An \((8/5)n\) upper bound for pancake sorting}
\author{Kazuyuki Amano}
\date{15 December 2026}

\begin{document}
\maketitle

\begin{abstract}
The \(n\)-th pancake number is the minimum number of prefix reversals
sufficient to sort any permutation of length \(n\).
In this note, we report a (seemingly successful) \mbox{attempt} to improve
the upper bound for the pancake number. Our new upper bound is
\(\lfloor(8/5)n\rfloor=\lfloor 1.6n\rfloor\).
This improves on the bound \((18/11)n+O(1)\approx 1.6364n\) of
Chitturi et al.\ (2009), which in turn improved on the bound
\((5/3)n+O(1)\approx 1.6667n\) obtained independently by Gates and
Papadimitriou (1979) and by Gy\H{o}ri and Tur\'an (1978).
Following a suggestion by Chitturi et al., we change the weights
assigned to singletons and blocks and further refine their case
analysis. Our proof gives flip sequences for 390,006 subcases,
compared with 2,220 in theirs. We obtained these sequences with
the assistance of OpenAI's Astra models. We have formalized the
proof presented here in Lean.
\end{abstract}

\section{Overview}\label{sec:overview}

The pancake problem asks how many prefix reversals suffice to sort every
permutation of length \(n\). A prefix reversal, or \emph{flip}, of length
\(k\) reverses the order of the first \(k\) entries, where \(2\le k\le n\).
For a permutation \(\pi\) of \(0,\ldots,n-1\), let \(d(\pi)\) denote the
minimum number of flips needed to transform \(\pi\) into the increasing
list \(\id_n=(0,\ldots,n-1)\). The \(n\)-th pancake number is
\(f(n)=\max_\pi d(\pi)\). Since relabeling commutes with prefix
reversals, \(f(n)\) is also the diameter of the pancake graph.
The problem first appeared as Problem E2569 under the name Harry
Dweighter~\cite{dweighter1975}. Computing \(d(\pi)\) for a given
unsigned permutation is NP-hard~\cite{bulteau2015}.

Gates and Papadimitriou~\cite{gates1979} proved that
\(f(n)\le (5n+5)/3\), a bound obtained independently by
Gy\H{o}ri and Tur\'an~\cite{gyori1978}.
Chitturi et al.~\cite{chitturi2009} improved the upper bound to
\((18/11)n+O(1)\) by refining the case analysis of Gates and
Papadimitriou. Their proof examines 2,220 subcases.

For the lower bound, Gates and Papadimitriou~\cite{gates1979}
proved that \(f(n)\ge 17n/16\) whenever \(16\mid n\).
Heydari and Sudborough~\cite{heydari1997} raised the bound to
\(15n/14\) for \(14\mid n\).
Peczarski~\cite{peczarski2026} extended this result to all \(n\ge6\)
by proving that \mbox{\(f(n)\ge\lfloor(15n+9)/14\rfloor\)}.%
\footnote{In a preprint posted on 14 December 2026,
Shapko~\cite{shapko2026} reported a stronger lower bound that
implies \(f(n)\ge (13/12)n\) for all \(n\ge 11\).}
The author~\cite{amano2025} showed that the stacks used by Heydari
and Sudborough can be sorted in \(15n/14+O(1)\) flips.

In this note, we improve the upper bound to \((8/5)n\), with no
additive constant.

\begin{theorem}\label{thm:main}
For every nonnegative integer \(n\), the \(n\)-th pancake number satisfies
\[
   f(n)\le \left\lfloor\frac{8n}{5}\right\rfloor .
\]
\end{theorem}

\newpage
\paragraph{Proof strategy.}
As in Chitturi et al.~\cite{chitturi2009}, we decompose the stack into
maximal runs of cyclically consecutive values, called \emph{components}.
Let \(s\) count the singletons and \(b\) the blocks of length at
least two. We seek a
nonempty sequence of flips whose length is at most the decrease it
produces in a potential function. In their conclusion, Chitturi et
al.~\cite[Section~5]{chitturi2009} suggested changing the weights of
singletons and blocks and looking for suitable flip sequences in a
larger number of subcases. Our improvement essentially follows
their suggestion.

Prior to establishing the \((8/5)n\) upper bound, we obtained two
intermediate results. We first proved the \((13/8)n+O(1)\) upper bound
using 12,304 subcases~\cite{amano138}, and subsequently proved the
\((21/13)n+O(1)\) upper bound using \mbox{102,052 subcases}
(unpublished).

\begin{table}[!htb]
\centering
\caption{Weights in \(\alpha s+\beta b\) and the decrease in this
linear term minus the cost of the six- and seven-flip sequences
discussed below.}
\label{tab:comparison}
\small
\begin{tabular}{@{}lccrrr@{}}
\toprule
Proof & \(\alpha\) & \(\beta\) & \(\alpha+2\beta-6\) &
  \(3\alpha+\beta-7\) & Subcases \\
\midrule
Chitturi et al.~\cite{chitturi2009} & \(18/11\) & \(24/11\) & \(0\) & \(1/11\) & 2,220 \\
\((13/8)n\) bound~\cite{amano138} & \(13/8\) & \(17/8\) & \(-1/8\) & \(0\) & 12,304 \\
Present bound & \(16/10\) & \(21/10\) & \(-2/10\) & \(-1/10\) & 390,006 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Changes from the proof of Chitturi et al.}
We use the nine basic cases of Gates and Papadimitriou~\cite{gates1979},
numbered as in Chitturi et al.~\cite{chitturi2009}
(see Table~\ref{tab:cases}). The main difficulty lies in Cases 3, 8,
and~9.
To obtain the \((8/5)n\) upper bound, we change the potential as follows.
\[
   \Phi_{\rm old}=\frac{18s+24b}{11}
   \quad\longrightarrow\quad
   \Phi_{\rm new}=\frac{16s+21b+h}{10}.
\]
Here \(h=1\) in these three cases and \(h=0\) otherwise.
For all three choices in Table~\ref{tab:comparison}, the standard
flip sequences suffice in the other six cases. In Cases 3, 8, and~9,
four flips join one singleton and two blocks into a single block.
If Case 6 or 7 follows, two more flips join two blocks. In the absence
of extra joins, the linear part decreases by \(\alpha+\beta\) and
then by \(\beta\). For Chitturi et al., the total decrease is
\(42/11+24/11=6\), just enough for the six flips. With our weights
it is only \(37/10+21/10=5.8\).

To see why we add \(h/10\), consider a sequence of seven flips that
eliminates three singletons and reduces the number of blocks by one.
The linear part decreases by exactly seven in the \((13/8)n\) proof
and by only \(6.9\) here. The term \(h/10\) makes up the difference
when the sequence starts in one of the three cases and ends outside
them. If it ends in one of them, we use the endpoint to find an
alternative sequence from the original stack.

Finally, Chitturi et al.\ reduce the stack to one block and allow
a constant number of flips to finish sorting. We stop the descent
when at most 15 components remain and include the cost of sorting
the remaining stack in our bound.

Our \emph{descent certificate} records the refinements of Cases 3, 8,
and~9 together with their flip sequences. We count one subcase per
recorded sequence. Subcases can overlap. Of the 390,006 sequences,
894 are conditional (see Section~\ref{sec:certificate}).
The GitLab repository \texttt{pancake-bound-8-5}%
\footnote{\,\url{https://gitlab.com/KazAmano/pancake-bound-8-5/-/tree/v1.0}}
contains two tables listing all 390,006 symbolic patterns and their flip sequences.%
\footnote{\,\url{https://gitlab.com/KazAmano/pancake-bound-8-5/-/tree/v1.0/patterns}}

\newpage
\paragraph{Discussion.}
Our motivation for this work is both to narrow the gap between the
upper and lower bounds on \(f(n)\) and to gain some insight into the
difficulty of determining \(f(n)\) exactly. The improvement from the
\((5/3)n\) upper bound of Gates and Papadimitriou to the \((18/11)n\)
upper bound of Chitturi et al.\ amounts to only \(n/33\) in the leading
term, yet the number of flip sequences to be considered increased to
more than 2,000. Our improvement to \((8/5)n\) amounts to only \(2n/55\)
in the leading term, yet our proof involves nearly 200 times as many
subcases. Although further improvements seem plausible, we suspect
that we are nearing the practical limits of this kind of case analysis,
in which we seek a suitable flip sequence for each subcase.

\paragraph{Formalization.}
We have formalized our proof of \(f(n)\le\lfloor 8n/5\rfloor\) in
Lean~4~\cite{lean4}. The formalization includes the proofs of the
Descent and Finishing Lemmas, as well as the verification of all
390,006 subcases. We have also verified in Lean that these subcases
correspond one-to-one to the rows of each of the two accompanying tables.
The formalization consists of approximately 17,000 lines of Lean code
in 250 modules. The verification scripts generate approximately
348~MB of input data. For further details, see Section~\ref{sec:verification}.

\paragraph{Outline of the paper.}
The remainder of this paper is organized as follows.
Section~\ref{sec:cases} introduces the notion of a component and
reviews the nine basic cases. Section~\ref{sec:potential} defines
our potential function and reduces the proof of Theorem~\ref{thm:main}
to two lemmas. Section~\ref{sec:refine} describes how we refine
Cases 3, 8, and~9. Section~\ref{sec:diagrams} introduces symbolic
diagrams, which we use in Section~\ref{sec:certificate} to prove
the first lemma. Section~\ref{sec:finish} proves the second lemma
by considering stacks with at most 15 components. Finally,
Section~\ref{sec:verification} explains how to reproduce the
computations and check the formal proof in Lean.

\paragraph{Use of AI.}
The proof was developed over the course of several months of dialogue
between the author and OpenAI's GPT models. It was completed by
OpenAI's Astra models (\mbox{GPT-6.2} and \mbox{GPT-6.3}).
The first draft of this paper was also generated by the models.
The author subsequently rewrote Section~\ref{sec:overview} and finally
proofread the entire manuscript with their assistance. Much of the
text from Section~\ref{sec:cases} onward was generated by the models,
and the author does not, at present, claim to understand all the
material in those sections.

\section{Components and the nine basic cases}\label{sec:cases}

For \(n\ge3\), write \(u\sim v\) if \(u-v\equiv\pm1\pmod n\).
The values form a cycle \(C_n\), whereas the positions form a linear
list from the top to the bottom of the stack. A \emph{component} is
a maximal contiguous sublist in which successive entries are neighbors
in \(C_n\). A singleton has one entry and a block has at least two.
Write \(m=s+b\) for the number of components.

Each component follows an interval of the value cycle in one direction.
Indeed, changing direction would repeat a label. Contracting the
intervals gives a cycle on the \(m\) components when \(m\ge3\).
Each component then has two distinct neighbors on this cycle. The
corresponding edges meet a block at its first and last labels, since
both neighbors of each interior label already lie in that block.

\begin{table}[!htb]
\centering
\caption{The nine basic cases, numbered as in
\cite[Table~1]{chitturi2009}. For a top block, \(x\) and \(y\) are
the outside neighbors of its first and last labels, respectively.
First and last refer to the current stack order.}
\label{tab:cases}
\begin{tabularx}{\linewidth}{@{}clX@{}}
\toprule
Case & Top component & Location of the neighboring labels \\
\midrule
1 & Singleton & At least one neighbor is a singleton. \\
2 & Singleton & At least one neighbor is first in a block. \\
3 & Singleton & Both neighbors are last in their blocks. \\
\addlinespace
4 & Block & \(x\) is a singleton. \\
5 & Block & \(x\) is first in a block. \\
6 & Block & \(x\) is last in a block and \(y\) is first in a block. \\
7 & Block & \(x\) and \(y\) are last in their blocks. \\
8 & Block & \(x\) is last in a block and \(y\) is a singleton below it. \\
9 & Block & \(x\) is last in a block and \(y\) is a singleton above it. \\
\bottomrule
\end{tabularx}
\end{table}

Table~\ref{tab:cases} is exhaustive for \(m\ge3\). With a singleton
on top, we give Case 2 priority over Case 1. If neither applies, both
neighbors are last in their blocks. With a block on top, we first
test Cases 4 and~5. If neither applies, \(x\) is last in a block
and the location of \(y\) determines which of Cases 6--9 applies.

\paragraph{Standard flip sequences.}
In Cases 1, 2, 4, and 5, a neighbor of the top label is first in a
lower component. Reversing the prefix immediately preceding that
component makes the desired adjacency. In Case 6, reverse the top
block and then the prefix preceding the block containing \(y\).
In Case 7, first reverse through \(y\), then reverse up to, but
excluding, the reversed top block. Both sequences join the original
top block to the block containing~\(y\).

Write \(\HH\) for the union of Cases 3, 8, and~9.
Table~\ref{tab:four} gives the four standard flips for each case.
A lowercase letter on its own denotes a singleton, and \(\bl ab\)
denotes a block with first label \(a\) and last label \(b\).
Each of \(X,Y,Z\) is a gap
containing an arbitrary list of whole components, possibly empty.
A singleton, a displayed block, or a gap occupies one \emph{cell}.
The successive cut lengths count cells in their current order.
A flip reverses both the cell order in the prefix and the contents
of every cell in it. We write \(\rev X\) for the reversal of \(X\).

For example, \((0,5,4,2,1,7,8,3,6)\) realizes Case 3.
The neighbors \(1\) and \(8\) of the top singleton \(0\) are last
in their blocks. Here \(X=(5,4)\), \(Y\) is empty, and
\(Z=(3,6)\). The four cuts in Table~\ref{tab:four} correspond to
prefix lengths \(5,4,7,2\) and give \((7,8,0,1,2,4,5,3,6)\).

\begin{table}[!htb]
\centering
\caption{The three four-flip sequences. The underlined cells join
into one block. Other joins may also occur.}
\label{tab:four}
\small
\begin{tabular}{@{}cllll@{}}
\toprule
Case & Initial cells & Neighbors & Cuts & Final cells \\
\midrule
3 & \(a\,X\,\bl bc\,Y\,\bl de\,Z\) & \(a\sim c,\ a\sim e\)
  & \seq{3,2,5,2} & \(Y\,\underline{\bl de\,a\,\bl cb}\,\rev X\,Z\) \\
8 & \(\bl ab\,X\,\bl cd\,Y\,e\,Z\) & \(a\sim d,\ b\sim e\)
  & \seq{5,4,5,3} & \(Y\,\underline{e\,\bl ba\,\bl dc}\,\rev X\,Z\) \\
9 & \(\bl ab\,X\,c\,Y\,\bl de\,Z\) & \(a\sim e,\ b\sim c\)
  & \seq{3,2,5,2} & \(Y\,\underline{\bl de\,\bl ab\,c}\,\rev X\,Z\) \\
\bottomrule
\end{tabular}
\end{table}

\section{The potential and the induction}\label{sec:potential}

Let \(h(\pi)=1\) if \(m\ge3\) and \(\pi\in\HH\), and put
\(h(\pi)=0\) otherwise. We multiply the potential by ten and
charge ten units per flip. Set
\begin{equation}\label{eq:budget}
 R=16s+21b=16m+5b,\qquad V=R+h,\qquad
 \cost=\max\{100,V\}.
\end{equation}
The minimum budget of \(100\) allows ten flips for a stack with very
few components. Primes denote quantities after a sequence of flips.
The following two lemmas suffice.

\begin{lemma}[Descent]\label{lem:descent}
If \(m\ge16\), there is a sequence of \(k\) legal flips, \(1\le k\le18\),
leading from \(\pi\) to a permutation \(\pi'\) with fewer components
and satisfying
\[
               10k+\cost(\pi')\le\cost(\pi).
\]
\end{lemma}

\begin{lemma}[Finishing]\label{lem:finish}
If \(n\ge3\) and \(m\le15\), then \(10d(\pi)\le\cost(\pi)\).
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the two lemmas]
For \(n\ge3\), induction on \(m\) gives \(10d(\pi)\le\cost(\pi)\).
Indeed, Lemma~\ref{lem:finish} supplies the initial cases, and in
the induction step Lemma~\ref{lem:descent} gives
\[
  10d(\pi)\le 10k+10d(\pi')\le 10k+\cost(\pi')\le\cost(\pi).
\]
Since \(h=0\) if \(b=0\), we have \(h\le b\). Thus
\(V\le16s+22b\le16(s+2b)\le16n\). For \(n\ge7\), also \(100\le16n\),
so \(10d(\pi)\le16n\). For \(2\le n\le6\), putting the largest
remaining label in its final position takes at most two flips at
each stage, and the last two labels require at most one. This costs
at most \(2n-3\le8n/5\) flips. The empty list and a one-element
list are already sorted. Integrality gives the result.
\end{proof}

\paragraph{Counting joins.}
During a descent we never cut inside an original component.
We may break an adjacency made by an earlier flip. Among the joins
between original components that are present at the end, specify
\(j\) of them, involving \(a\) distinct original singletons. If we
merge only across the specified joins, we obtain
\[
  m_*=m-j,\qquad s_*=s-a,\qquad b_*=b-j+a .
\]
Each join removes one boundary, and exactly \(a\) singletons are
absorbed into blocks. For \(k\) flips, define the
\emph{excess} of the specified joins by
\begin{equation}\label{eq:excess}
   R_*=16m_*+5b_*, \qquad
   \delta=R-R_*-10k=21j-5a-10k .
\end{equation}
If there are \(x\) further joins involving \(y\) additional singletons,
then \(m'=m-j-x\), \(b'=b-j+a-x+y\), and
\begin{equation}\label{eq:extra}
  R-R'-10k=\delta+21x-5y\ge\delta+11x .
\end{equation}
Here \(0\le y\le2x\) and \(j+x\le k\), since a flip creates at
most one new adjacency. Consequently
\begin{equation}\label{eq:test}
     V-10k-V'\ge\delta+11x+h-h'.
\end{equation}
When a symbolic sequence includes trivial flips, we use its full
length for \(k\) in these estimates. Deleting the trivial flips
only improves the bound.

\paragraph{Allowing for the last ten flips.}
For \(m\ge16\), we have \(\cost=V\). In addition to
\(10k+V'\le V\), we must show \(10k+100\le V\).
For the standard sequences of at most six flips this follows from
\(V\ge16m\ge256\). In the certificate, \(1\le j\le11\) and
\(\delta+h\ge0\), so \(V\ge10k+R_*\). If \(m-j\ge6\), then
\(b_*\ge1\) gives \(R_*\ge16\cdot6+5=101\).
The only remaining possibility is \(m=16,\ j=11\). In each of
the 24 sequences with \(j=11\), the certificate gives \(a\ge9\)
and specifies at least six blocks in the initial stack. Hence
\[
   b_*\ge6-11+9=4,\qquad R_*\ge16\cdot5+5\cdot4=100 .
\]
This argument applies even if extra joins reduce the actual number
of components below five.

\section{Refining the three remaining cases}\label{sec:refine}

The standard sequences have the following excesses. The letters
\(S\) and \(B\) refer to a singleton and a block, respectively.
\begin{center}
\begin{tabular}{@{}clrrrr@{}}
\toprule
Cases & Operation & \(k\) & \(j\) & \(a\) & \(\delta\) \\
\midrule
1 & Join \(S,S\) & 1 & 1 & 2 & 1 \\
2, 4 & Join \(S,B\) & 1 & 1 & 1 & 6 \\
5 & Join \(B,B\) & 1 & 1 & 0 & 11 \\
6, 7 & Join \(B,B\) & 2 & 1 & 0 & 1 \\
3, 8, 9 & Join \(S,B,B\) & 4 & 2 & 1 & \(-3\) \\
\bottomrule
\end{tabular}
\end{center}
The first four rows give \(\delta\ge1\), so \eqref{eq:test} suffices
even if the endpoint lies in \(\HH\).

Suppose now that \(\pi\in\HH\) and \(m\ge16\). The four flips in
Table~\ref{tab:four} suffice if they give even one extra join.
Otherwise, we examine the top of the resulting stack. Cases 2, 4,
and~5 allow a one-flip join with excess at least 6. This compensates
for the deficit of 3. For the remaining cases we use four symbols.
\begin{itemize}
\item \rowname{H} denotes Cases 3, 8, and~9, and \rowname{C} denotes
Cases 6 and 7.
\item In \rowname{F} the top is a singleton, one neighbor is a
singleton, and the other is last in a block.
\item In \rowname{U} the top singleton has two singleton neighbors.
\end{itemize}
Write \(J\) for the flip joining the top singleton to a neighboring
singleton. In \rowname{F} the choice is forced. In \rowname{U} we
choose the neighbor closer to the top of the current stack. Each
\(J\) preserves all current joins and creates exactly one new join.

\paragraph{How far to look ahead.}
First consider the stack after the four flips. For \rowname{H},
\rowname{F}, and \rowname{C} we use the certificate of
Sections~\ref{sec:diagrams} and~\ref{sec:certificate}.
In \rowname{U} the certificate handles some configurations directly.
For each remaining configuration we tentatively apply \(J\).
After this fifth flip we may again finish with a one-flip join of
excess at least 6. For \rowname{H} and \rowname{C} we use the
certificate. For each unresolved \rowname{F} or \rowname{U} we
tentatively apply \(J\) once more.

If the resulting stack is outside \(\HH\), then the four flips and
the two singleton joins suffice. Indeed, the three successive excesses
are \(-3,1,1\), and \(h-h'=1\), so
\[
                 -3+1+1+(1-0)=0 .
\]
If the stack is again in \(\HH\), the certificate supplies an
alternative sequence. All tests involve at most six flips and leave
at least \(16-6=10\) components. A test tells us which subcase to
use. Whenever we use an alternative, we apply it to the
\emph{original} permutation and charge only for that sequence.

\section{Symbolic diagrams and their refinements}\label{sec:diagrams}

A diagram consists of cells as in Table~\ref{tab:four} together with
required edges of the value cycle between named labels. A stack
\emph{realizes} a diagram if the named cells are maximal components
of the indicated types and in the indicated order, the gaps expand
to lists of whole components, and every required edge holds.
Blocks have length at least two, gaps may be empty, and there may
be additional edges of the value cycle.

A cut after \(q\) cells lifts to the physical cut after the sum of
their current lengths. The identity \(\rev{XY}=\rev Y\,\rev X\)
shows by induction that expanding the result of the symbolic flips
gives the same stack as applying the lifted flips to the expansion.
This also holds for empty gaps. Cuts of length zero or one have no effect and are
deleted. To score the sequence, scan its final list of oriented
cells and count each contact between consecutive named cells whose
touching labels form a required edge. This supplies \(j\) and \(a\)
in \eqref{eq:excess}. In particular, a contact across an empty gap
that was missed by the scan can only improve \eqref{eq:extra}.

\begin{lemma}[Refining an endpoint]\label{lem:pullback}
Fix a diagram and a trial sequence. Consider the realizations in
which the only final joins are the ones counted by the scan and at
least three components remain. For each of the types \rowname{H},
\rowname{F}, \rowname{C}, and \rowname{U}, a finite family of refinements
of the initial diagram covers every such realization of that final type.
\end{lemma}

\begin{proof}
Merge the named cells across the counted joins, keeping the two outer
endpoints of each resulting block. In a realization under consideration,
each final component is either one of the resulting named components
or an original component inside a gap. Indeed, no flip cuts a gap,
and any other merging would be an extra join.

In this list, enumerate all placements of the final top component
and its two neighbors on the contracted value cycle. These three
components are distinct. Each named component of the right type can
be used at most once, and a gap may supply one, two, or all three.
Leave independent gaps between and around the components exposed
in a gap. No named component may precede the top, and all gaps
preceding it must be empty. Add the two value edges required by
the chosen type, trying each possible order and orientation.

Return each subdivided gap to its initial position, reversing its
parts and their orientations if the gap was reversed. For each
trial cut, sum the new cell counts of the cells preceding the old
cut at that step. The new cuts reproduce the same physical flips.
Every realization supplies one of these choices by inspection of
its endpoint, and at most three components have been exposed.
\end{proof}

\paragraph{Further subdivisions.}
We also refine a diagram at the start in either of two ways.
For a named label with a neighbor still unspecified, try every
eligible named label outside its component. Also try placing the
neighbor in each gap, either as a singleton or at either end of a
new block. Leave a gap on each side of the new component and record
the edge. Alternatively, inspect the end of a gap. It is empty,
ends in a singleton, or ends in a block. In the last two cases the
preceding part remains a gap. These alternatives cover every
realization, irrespective of the lengths of the gaps.

\paragraph{Exclusions.}
A singleton has at most two external neighbors, and a block endpoint
has at most one. An external edge cannot lie within a component.
A required adjacency across a boundary of consecutive named cells
at the start contradicts maximality. Finally, a cycle of required
edges on the contracted components must be the entire value cycle.
If it omits a named component the diagram is impossible. Otherwise
the gaps must all be empty. Whenever the verifier discards such a
diagram, or a diagram with no gaps, on grounds of size, it checks
that there are at most 15 components.

\section{Verification of the descent certificate}\label{sec:certificate}

Each subcase in the certificate starts in \(\HH\), so \(h=1\). An
\emph{ordinary} sequence has \(\delta\ge0\), so \eqref{eq:test}
gives \(10k+V'\le V\) for either value of \(h'\). A \emph{conditional} sequence
has \(\delta=-1\). It suffices if an extra join occurs or
\(h'=0\). The only remaining possibility is \(x=0\) and \(h'=1\).
For this possibility we generate the refinements of
Lemma~\ref{lem:pullback} for type \rowname{H} and check an alternative
on every resulting diagram. If a refinement already reveals an
extra join, the conditional sequence itself suffices.

To see that enough components remain to apply the lemma, observe that
\[
   21j-5a-10k=-1 \quad\Longrightarrow\quad j\equiv4\pmod5 .
\]
All sequences have \(1\le j\le11\). Thus \(j=4\) or \(9\), and
when \(x=0\) at least \(16-9=7\) components remain.

\paragraph{An example.}
Consider the first conditional sequence in the \rowname{F} row
for Case 3. Its initial diagram is
\[
 a\,X_1\,\bl bc\,d\,X_2\,e\,X_3\,\bl fg\,X_4\,\bl hi\,X_5,
 \qquad a\sim c,\quad a\sim i,\quad d\sim e,\quad d\sim g .
\]
The cuts \(\seq{6,2,8,5,2,10,7}\) give
\[
 X_3\,\underline{\bl fg\,d\,e}\,\rev{X_2}\,X_4\,
       \underline{\bl hi\,a\,\bl cb}\,\rev{X_1}\,X_5 .
\]
The four joins in the underlined strings involve three singletons,
so \(\delta=84-15-70=-1\).
This is the seven-flip calculation of Table~\ref{tab:comparison}.
If there is no extra join and the endpoint is in \(\HH\), the
refinement gives 79 diagrams. Each receives a replacement sequence
or a further subdivision.

\begin{table}[!htb]
\centering
\caption{Refinements after the four standard flips. Successive letters
record the trial types after flips 4, 5, and 6, as applicable.
An extra join may allow us to stop earlier. The last two columns
count sequences at all depths within each row.}
\label{tab:layers}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Row & Initial diagrams & Carried forward & Conditional & All sequences \\
\midrule
\rowname{H}   & 84     & 0   & 61  & 9,030 \\
\rowname{F}   & 42     & 0   & 85  & 12,815 \\
\rowname{C}   & 138    & 0   & 2   & 583 \\
\rowname{U}   & 18     & 15  & 0   & 3 \\
\addlinespace
\rowname{UH}  & 1,203  & 0   & 9   & 4,568 \\
\rowname{UC}  & 1,742  & 0   & 0   & 1,761 \\
\rowname{UF}  & 714    & 74  & 0   & 640 \\
\rowname{UU}  & 342    & 227 & 0   & 115 \\
\addlinespace
\rowname{UFH} & 11,201 & 0   & 269 & 150,565 \\
\rowname{UUH} & 34,267 & 0   & 468 & 209,926 \\
\midrule
Total & 49,751 & 316 & 894 & 390,006 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Checking the cover.}
Table~\ref{tab:layers} follows the tests of Section~\ref{sec:refine}.
For example, \rowname{UFH} means that the four flips yield
\rowname{U}, the join to the upper neighbor yields \rowname{F}, and
the forced join yields \rowname{H}. The verifier starts with the
three diagrams in Table~\ref{tab:four} and generates the first four
rows by Lemma~\ref{lem:pullback}. Later rows use only the diagrams
carried forward from the row obtained by deleting the last letter.
Within a row, two initial diagrams can be identified when their
cells, required edges, and first four cuts agree after renaming.

Together with the standard moves and stopping rules of
Section~\ref{sec:refine}, these diagrams cover every initial stack
in \(\HH\) with at least 16 components. For example, a refinement
made at the fifth flip may reveal a third join at the fourth flip that
the fifth flip destroys. In such cases we stop after four flips.
On every realization that still needs a fifth or sixth flip,
the preceding joins are precisely the ones counted, and each
successive \(J\) creates just one more. Thus the hypotheses of
Lemma~\ref{lem:pullback} hold at each necessary test.

\begin{proof}[Proof of Lemma~\ref{lem:descent}]
The verifier regenerates the children at each subdivision and
checks that all required children are present. It replays every
sequence on the initial cells and checks the cuts, \(k,j,a\), and
\(\delta\). There are 771 subdivisions specifying a value neighbor
and four inspecting the end of a gap. The 894 conditional sequences
have 318,004 children in total. The remaining 389,112 sequences
are ordinary. Induction from the leaves therefore gives a valid
sequence for every realization in each row, except for those
explicitly carried forward. No diagram is carried forward from
the last two rows.

Every sequence has \(1\le k\le18\) and \(1\le j\le11\). The check
for \(j=11\) gives the additional bounds on \(a\) and \(b\) used
in Section~\ref{sec:potential}. The standard moves and the certified
sequences thus give both \(10k+V'\le V\) and \(10k+100\le V\).
At least one legal flip remains after deleting trivial flips,
since the number of components decreases. This proves the lemma.
\end{proof}

\section{Sorting the last fifteen components}\label{sec:finish}

Let \(L(m,b)\) be an upper bound on the number of flips sufficient
to sort a stack with \(m\) components, of which \(b\) are blocks.
For \(m=1\), the permutation is a rotation of the target or its
reverse. After a possible full reversal, write it as \(XY\) with
\(YX=\id_n\). The three prefix lengths \(|X|,n,|Y|\) give
\[
       XY\longmapsto\rev X Y\longmapsto\rev Y X\longmapsto YX .
\]
We omit any reversal of length zero or one. Thus \(L(1,1)=4\) suffices.

\subsection{Distances for at most nine components}

Represent each block by a signed item, positive if the block follows
the increasing direction around the value cycle. A singleton is an
item of either sign. A prefix reversal reverses the order of the
items in the prefix and changes their signs. Every such operation
can be performed on the expanded stack in at most one flip.

For each initial order and each assignment of the block signs,
minimize the distance to the all-positive target over the free
signs of the original singletons. Take the maximum of these minima over
the initial orders, the positions of the blocks and their prescribed
signs. The minimization is valid because a singleton has the same
expansion in either orientation. Conversely, for any sorting sequence
that ignores the singleton signs, we may set each initial sign by
the parity of the number of flips that include that singleton.

\paragraph{Two through six components.}
If the boundary between \(n-1\) and \(0\) on the value cycle lies outside the
blocks, label the items \(1,\ldots,m\) in target order. Otherwise
split the unique block crossing that boundary into two pieces,
giving \(u=m+1\) items. In the initial stack the pieces are
consecutive in the order \((+u,+1)\) or \((-1,-u)\).
We prescribe both signs, even for a piece of length one, so
\(b+1\) signs are fixed. Both kinds of initial stack can now be
sorted to a fixed positive order. Breadth-first search from that
order gives the two columns of the upper part of
Table~\ref{tab:bfs}. Take their entrywise maximum for \(L(m,b)\).

\paragraph{Seven through nine components.}
Leave every block intact and take all rotations of the positive
increasing order as targets. Start the breadth-first search from
all these rotations. Expansion gives an increasing rotation of the
original labels. We allow up to three more flips for the final
rotation, as in the case \(m=1\). Cyclically relabeling all items
preserves both the set of targets and the possible moves. We can
therefore fix the bottom label while retaining its sign, leaving at most
\(8!\,2^9=20{,}643{,}840\) signed states.

\begin{table}[htbp]
\centering
\caption{Distances for contracted orders. Each list is indexed by
\(b=0,\ldots,m\). In the split column the first zero represents
an empty class. The lower part excludes the final rotation cost.}
\label{tab:bfs}
\begin{tabular}{@{}rll@{}}
\toprule
\(m\) & Fixed target, no split & Fixed target, one split \\
\midrule
2 & \(1,3,4\) & \(0,4,5\) \\
3 & \(3,4,6,6\) & \(0,5,7,7\) \\
4 & \(4,5,7,8,8\) & \(0,7,8,8,9\) \\
5 & \(5,7,8,9,10,10\) & \(0,8,9,10,10,10\) \\
6 & \(7,8,9,10,11,11,12\) & \(0,9,10,11,11,12,12\) \\
\midrule
\(m\) & \multicolumn{2}{l}{Distance to an increasing rotation} \\
\midrule
7 & \multicolumn{2}{l}{\(7,8,8,9,10,10,11,11\)} \\
8 & \multicolumn{2}{l}{\(8,9,9,10,11,11,12,12,13\)} \\
9 & \multicolumn{2}{l}{\(9,10,11,11,12,13,13,13,14,14\)} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{A recurrence for ten through fifteen components}

For \(10\le m\le15\) we use the standard moves of Section~\ref{sec:cases}.
Here \(k\) bounds the number of flips from above. We charge two flips
for joining two blocks even in Case~5, where one suffices.

With \(s=m-b\), the choices of \((j,a,k)\) are as follows.
\[
\begin{array}{ccl}
\mbox{Join} & (j,a,k) & \mbox{Required components}\\
\hline
 S,S   &(1,2,1)&s\ge2\\
 S,B   &(1,1,1)&s\ge1,\ b\ge1\\
 B,B   &(1,0,2)&b\ge2\\
 S,B,B &(2,1,4)&s\ge1,\ b\ge2
\end{array}
\]
For each choice take all integers \(x,y\) satisfying
\[
  0\le x\le k-j,\quad 0\le y\le\min\{2x,s-a\},\quad
  1\le b-j+a-x+y\le m-j-x .
\]
Set
\begin{equation}\label{eq:rec}
   L(m,b)=\max\bigl\{k+L(m-j-x,b-j+a-x+y)\bigr\}
\end{equation}
over these choices. By Section~\ref{sec:potential}, a move of actual
length \(\ell\le k\) satisfies \(j+x\le\ell\le k\). Thus the maximum
includes its endpoint and charges at least its actual cost. Including
unrealizable choices is harmless for an upper bound. The first
argument on the right is between \(6\) and \(m-1\), so we can use
the recurrence in order of increasing \(m\). Outside \(\HH\), we
may omit the last choice in the current step. Call the resulting
bound \(L_0(m,b)\).

\begin{table}[!htb]
\centering
\caption{Bounds from \eqref{eq:rec}. The last column is the minimum
of \(16m+5b-10L(m,b)\) over \(0\le b\le m\).}
\label{tab:rec}
\small
\begin{tabular}{@{}rlr@{}}
\toprule
\(m\) & \(L(m,0),\ldots,L(m,m)\) & Minimum \\
\midrule
10 & \(14,15,16,16,17,18,18,19,19,20,19\) & \(5\) \\
11 & \(16,17,17,18,19,19,20,20,21,21,22,21\) & \(6\) \\
12 & \(18,18,19,20,20,21,22,22,23,23,24,24,23\) & \(2\) \\
13 & \(19,20,21,21,22,23,23,24,24,25,25,26,26,25\) & \(3\) \\
14 & \(21,22,22,23,24,24,25,26,26,27,27,28,28,28,27\) & \(-1\) \\
15 & \(23,23,24,25,25,26,27,27,28,28,29,29,30,30,30,29\) & \(0\) \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Lemma~\ref{lem:finish}]
For \(m\le5\) we have \(10L(m,b)\le100\le\cost\). For \(m=6,7,8,9\) the
minimum of \(R-10L(m,b)\) is \(1,2,8,9\), respectively.
Table~\ref{tab:rec} leaves only \(m=14\) to consider. The three
entries with \(10L>R\) are
\[
\begin{array}{c|rrr}
 b & 7&9&11\\ \hline
 R &259&269&279\\
 L(14,b)&26&27&28\\
 L_0(14,b)&25&26&27
\end{array}
\]
For \(\pi\in\HH\) we have \(10L=R+1=V\) in all three entries.
Otherwise \(10L_0\le R\). This proves \(10d(\pi)\le\cost(\pi)\)
and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Reproduction and formal verification}\label{sec:verification}

\paragraph{The descent certificate.}
Run \mbox{\texttt{node supplement/verify.mjs}} from the root of the
GitLab repository using Node.js~24. The verifier constructs the diagrams
from the three initial cases, checks the symbolic cuts, and recomputes
the joins, excesses, and distance tables. Of the 390,006 sequences,
113,199 start in Case 3, 115,886 in Case 8, and 160,921 in Case~9.

The option \texttt{-{}-mixed} also checks the distances by leaving
the original singletons unsigned throughout the search. This calculation
visits 833,715,684 states and gives the same entries in
Table~\ref{tab:bfs}.

\paragraph{Formalization in Lean.}
We formalized the proof of Theorem~\ref{thm:main} in Lean~4.19.0.
The proof of Lemma~\ref{lem:descent} uses all 390,006 subcases in
Table~\ref{tab:layers}, including the 894 conditional ones.
For \(m\ge16\), it gives a sequence of \(k\) legal flips,
\(1\le k\le18\), that reduces \(m\) and satisfies
\(10k+\cost(\pi')\le\cost(\pi)\). The proof of Lemma~\ref{lem:finish}
uses the distance bounds and recurrence of Section~\ref{sec:finish}.
Induction on \(m\) then gives \(10d(\pi)\le\cost(\pi)\) for \(n\ge3\).

The theorem \texttt{complete\_correspondence} in \texttt{Publication.lean}
verifies that \texttt{cases.txt} and \texttt{cuts.tsv} agree with the
Lean data on the diagrams, prescribed adjacencies, cuts, and values
of \(k\), \(j\), \(a\), and \(\delta\).

The Lean sources and verification log are in \texttt{lean-paper/}.
To verify the proof, run \mbox{\texttt{node lean-paper/verify.mjs}}
from the repository root. This also checks that the only axioms used are
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The earlier proof in \texttt{lean/} uses a different certificate.

\paragraph*{Acknowledgments.}
This work was supported in part by JSPS KAKENHI Grant Number JP25K14984.

\begingroup
\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{4pt plus 1pt minus 1pt}
\bibliographystyle{plainnat}
\bibliography{references}
\endgroup

\end{document}